%% file: main.tex
\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\input{glyphtounicode}\pdfgentounicode=1
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,longtable}
\usepackage{microtype,enumitem}
\usepackage[unicode,breaklinks,hidelinks]{hyperref}
\usepackage{aimr-frontmatter}
\hypersetup{pdftitle={Quantitative bounds for the three-block Aluthge transition},pdfauthor={Robert Barritz},pdfsubject={Preprint Version 2; candidate power-law bound}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\T}{\mathcal T}
\newcommand{\CC}{\mathcal C}
\newcommand{\FF}{\mathcal F}
\newcommand{\GG}{\mathcal G}
\newcommand{\up}{\operatorname{up}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\ip}[2]{\left\langle#1,#2\right\rangle}
\newcommand{\Zref}{\mathcal Z}
\newcommand{\calC}[2]{C_{#1,#2}}
\newcommand{\dd}{\mathrm d}
\newcommand{\suppfile}{\nolinkurl{ALUTHGE_QUANTITATIVE_TRANSITION_SUPPORT_VERSION_2.zip}}
\PaperTitle{Quantitative bounds for the three-block Aluthge transition}
\PaperAuthors{Robert Barritz}
\PaperPublicVersion{2}
\PaperEditionDate{1 November 2026}
\begin{document}
\PaperTitleBlock
\begin{abstract}
Three fixed Jordan blocks are joined by two positive links that vanish as powers of a small parameter. We give a quantitative estimate for ordinary half Aluthge iteration across the transition between balanced and separated mergers. In a moving triangular gauge, the error against the calibrated positive bidiagonal reference is bounded, uniformly over all observation times $m\ge m_0$, by
$C[(m_0+1)^{-\rho}+\varepsilon^\eta]$ for every fixed $0<\rho<1/2$ and some constructible $\eta>0$.
The exponent gap ranges over an arbitrary shrinking envelope, independently of the diverging lower observation time. Constants and sufficient finite thresholds have terminating constructions, although general numerical values are not evaluated. Cubic tangency and energy decay give polynomial growth of finite-prefix derivatives and polynomial lower bounds for positive link multipliers. These bounds permit a power-scale prefix. The proof controls the actual discrete prefixes in coordinates obtained by dividing higher entries by their first-link path products. A filtration by the two cuts retains the mixed outer term without assuming small initial ratios. A discrete transverse tube and non-expansive logarithmic comparison with integrable forcing then control the entire future without a factor depending on the waiting time between mergers.
\end{abstract}
\PaperAssuranceStatus{The results are provisional candidates, supported by the conventional argument given here and finite algebraic diagnostics. Adversarial AI review examined the integrated power-law argument and found no mathematical defect in its examined scope. The mathematical review had prior-context exposure. A later fresh-context readability review found the specialist argument reconstructible. The supporting checkpoints have been checked, and the readability assessment is accepted with its nonmathematical administrative deviation explicitly recorded. No human mathematical examination is recorded and the general theorem has not been formally verified. The load-bearing arguments still lack verification sufficient to treat the results as established; AI review agreement and finite examples do not supply that assurance. The constant constructions have not been implemented as a general numerical accuracy certificate. Section~\ref{sec:assurance} and the accompanying report describe the evidence and its limits.}
\input{sections/introduction}
\input{sections/statement}
\input{sections/background}
\input{sections/entry}
\input{sections/comparison}
\input{sections/assembly}
\input{sections/assurance}
\appendix
\input{sections/effectivity}

\input{sections/references}
\end{document}

%% file: sections/introduction.tex
\section{Introduction}

The convergence of iterated Aluthge transforms does not by itself describe how a nearly disconnected Jordan chain merges. The one-link, separated-merger, balanced-merger and transition papers~\cite{OneLink,Separated,Balanced,Transition} describe calibrated profiles for that problem. Balanced mergers occur on comparable scales; separated mergers have distinct early and late scales. The transition allows the exponent gap to shrink independently of the lower observation time. The first quantitative edition~\cite{QuantitativeV1} bounded the profile error by a negative power of $\log(1/\varepsilon)$. Here we improve that term to a positive power of $\varepsilon$, at the same fixed-data, real positive three-block scope. This is Version 2 of that quantitative paper.

For every fixed rational $0<\rho<1/2$, the all-time error is at most
$C[(m_0+1)^{-\rho}+\varepsilon^\eta]$, with a constructible $\eta>0$. The exponent need not be optimal and the constants may be very large. The claim concerns mathematical effectivity, not a practical numerical accuracy certificate or a uniform theorem with varying data.

\paragraph{The mechanism and the new step.}
Divide a higher triangular entry by the product of the first links between its endpoints. These ratios measure error relative to the small joining links. An additive matrix estimate alone is insufficient: division by a tiny path product could magnify it without bound. Zero whole-cut invariance makes the divisions removable before a remainder is estimated.

The decisive improvement is polynomial control of the finite-prefix derivatives and of the reciprocal link multipliers. The matrix map is tangent to the identity through quadratic order. Together with $1/m$ energy decay, this makes its one-step derivative $1+O(1/m)$, rather than merely a fixed number greater than one. Its product grows polynomially. The logarithms of positive first-link multipliers also vanish quadratically at zero, giving polynomial lower bounds. Whole-cut division and sign symmetry then bound the change in each relative coordinate by a polynomial in the prefix length times $\delta_1^2+\delta_2^2$. This is the crux of Section~\ref{subsec:polynomial}.

The remaining architecture is retained from the logarithmic edition and rederived here. At the disconnected family, cut degree forces a global triangular recurrence: the two adjacent families are affine linear, and the outer family is linear in itself with lower-class forcing. It proves eventual relative smallness without assuming it. After entry, a discrete transverse tube makes the squared higher-diagonal contribution integrable in logarithmic time. In the $K^{-1}$ metric on squared-link logarithms, the drift is non-expansive: errors do not amplify, and only the entry error and integrable forcing remain. This controls the entire future without a factor depending on the waiting duration between mergers. A prefix of length $\min(m_0,\lfloor\varepsilon^{-\chi}\rfloor)$ now yields the power-law estimate.

\paragraph{Attribution and context.}
The four companions supply the problem, normalizations, positive bidiagonal reference, logarithmic metric and weighted cut-product calibration. In particular the cut product is an imported device. The previous quantitative edition supplied relative entry of the actual discrete family and the direct all-time comparison. The contribution of this successor is the polynomial finite-prefix estimate and the resulting power-law assembly. All needed arguments are included below; the predecessor is cited for attribution rather than used as a circular premise.

Antezana, Pujals and Stojanoff~\cite{APS} prove general matrix convergence and discuss exponential rates in the diagonalizable setting. Here the unipotent Jordan structure is nontrivial and two joining parameters vanish. Izumi's flow approximation~\cite{Izumi} varies the transform parameter, whereas ours is fixed at one half. The inverse-transform setting of Antezana and Lim~\cite{AL} is also different. Polynomial accumulation of near-identity variational growth is elementary; no new general derivative-growth principle is claimed. These observations locate the result without certifying exhaustive novelty. The support records the dated source checks and their coverage limits.

\paragraph{Reading guide.}
The intended reader knows polar and Cholesky decompositions, analytic matrix functions and elementary finite-dimensional ODE stability. Section~\ref{sec:statement} fixes the reference and exact quantifiers. Section~\ref{sec:background} obtains energy decay and disconnected entry. Section~\ref{subsec:filtration} explains the mixed cut coordinates, including the $(1,1,2)$ example. Section~\ref{subsec:polynomial} proves the new polynomial bounds. Section~\ref{sec:comparison} supplies the duration-independent comparison, and Section~\ref{sec:assembly} chooses the growing prefix and finite thresholds only after their constants have been constructed. Appendix~\ref{app:effectivity} specifies the terminating constructions.

\begin{center}\small
\begin{tabular}{ll}
\toprule
Notation & Role\\\midrule
$N_m,\ Z_m=\sqrt{m+1}N_m$ & actual triangular and rescaled iterates\\
$\delta_1,\delta_2;\ c_1,c_2$ & weak entries and their two cuts\\
$r_{ij},\ S_m$ & path ratios and weighted transverse size\\
$f_{i,M},\ \mathfrak a_M$ & positive multipliers and log calibration\\
$h_*,\ \eta$ & reference entrance radius and final rate exponent\\
$k_{\rm pref},\chi$ & polynomial growth degree and prefix exponent\\
$A,\ \overline A$ & entry constant and bound on initial coefficients\\
$C_{\rm bg},C_{\rm z},C_{\rm ref0}$ & local background, zero-cut and reference constants\\\bottomrule
\end{tabular}
\end{center}

%% file: sections/statement.tex
\section{Setup and quantitative statement}\label{sec:statement}

All matrices are real, and unqualified norms are Frobenius norms. Let $J_k$ have ones on its first superdiagonal and zeros elsewhere. Define the positive bidiagonal matrix $W_k$ by
\[
 (W_k)_{i,i+1}=2\sqrt{i(k-i)},\qquad 1\le i<k,
\]
and put $W_1=0$. Fix positive integers $p,q,r$, write $n=p+q+r$, and set
\begin{equation}\label{eq:data}
 \begin{gathered}
 \gamma_1=\frac{p+q}{4},\quad \gamma_2=\frac{q+r}{4},\quad
 C_1=\calC pq,\quad C_2=\calC qr,\\
 \calC uv=\bigl[2^{u+v-2}(u-1)!(v-1)!\bigr]^{-1/2}.
 \end{gathered}
\end{equation}
Here $u,v$ in the last expression denote arbitrary positive block sizes. The disconnected core is $P=W_p\oplus W_q\oplus W_r$.

For a strictly upper triangular $N$, let
\begin{equation}\label{eq:map}
 \T(N)=RNR^{-1},\qquad R^T R=|I+N|,
\end{equation}
where $R$ is upper triangular with positive diagonal. This is the moving triangular representative of the half Aluthge transform. Indeed, if $\mathcal Q=|I+N|^{1/2}R^{-1}$, then $\mathcal Q$ is orthogonal and
\[
 \Delta(I+N)=\mathcal Q[I+\T(N)]\mathcal Q^T.
\]
Unitary equivariance permits iteration of this identity. Thus the matrix conclusion below is in this specified moving gauge; its norm consequence is unitary invariant.

Let $\up A$ denote the strictly upper part of $A$ together with half its diagonal, and define
\begin{equation}\label{eq:fields}
 \CC(N)=N^TN-NN^T,\qquad
 \FF(N)=\frac18[\up\CC(N),N],\qquad \GG(Z)=\frac12Z+\FF(Z).
\end{equation}
The positive bidiagonal reference with entrances $A_1,A_2>0$ is the unique entire positive bidiagonal solution $Z_{A_1,A_2}$ of $Z'=\GG(Z)$ for which the internal first links tend to those of $P$ as $\theta\to-\infty$, and
\begin{equation}\label{eq:entrance}
 Z_{p,p+1}(\theta)\sim A_1e^{\gamma_1\theta},\qquad
 Z_{p+q,p+q+1}(\theta)\sim A_2e^{\gamma_2\theta}.
\end{equation}
Existence, uniqueness under these limit-only conditions and the effective entrance bounds used here are proved in Lemma~\ref{lem:reference}.

Fix real $a,b,\beta>0$ and put
\begin{equation}\label{eq:transition}
 \alpha_0=\beta\gamma_1/\gamma_2,\quad
 \kappa_0=\beta/\gamma_2,\quad L=\log(1/\varepsilon),\quad T=\kappa_0L,
 \qquad \Zref_s=Z_{aC_1e^{-s},\,bC_2}.
\end{equation}
Start the discrete iteration at
\begin{equation}\label{eq:initial}
 N_0(\varepsilon,d)=J_p\oplus J_q\oplus J_r
       +a\varepsilon^{\alpha_0+d}E_{p,p+1}
       +b\varepsilon^\beta E_{p+q,p+q+1},\qquad
 N_{m+1}=\T(N_m).
\end{equation}

\begin{theorem}[Quantitative transition bound]\label{thm:main}
For the fixed data above and every rational $0<\rho<1/2$, there are computably constructible positive rational $C,d_*,\varepsilon_*,\eta$ and an integer $m_*\ge1$ with the following property. Let $\omega(\varepsilon)>0$ tend to zero, and let the integer $m_0(\varepsilon)$ tend to infinity, without any monotonicity or relation between them. At every $0<\varepsilon\le\varepsilon_*$ satisfying
\begin{equation}\label{eq:conditions}
 \omega(\varepsilon)\le d_*,\qquad m_0(\varepsilon)\ge m_*,
\end{equation}
one has
\begin{align}\label{eq:main}
 &\sup_{|d|\le\omega(\varepsilon)}\ \sup_{\substack{m\ge m_0(\varepsilon)\\m\in\mathbb N}}
 \norm{\sqrt m\,N_m(\varepsilon,d)-\Zref_{dL}(\log m-T)}\notag\\
 &\hspace{30mm}\le C\bigl[(m_0(\varepsilon)+1)^{-\rho}+\varepsilon^\eta\bigr].
\end{align}
The constants can be constructed from the block sizes, $\rho$, a rational $\overline A\ge\max(a,b,1)$ and a rational $0<\beta_-\le\beta$.
\end{theorem}

No computability of arbitrary real parameters is imposed: any fixed rational bounds $\overline A$ and $\beta_-$ as specified above suffice. Nor does the theorem produce convergence moduli for arbitrary functions $\omega$ or $m_0$. Conditions~\eqref{eq:conditions} are pointwise finite tests; the stated limits ensure them eventually. The proof bounds each $|d|\le d_*$ and integer $m\ge m_*$ with the same constants; the functions $\omega$ and $m_0$ select the gap and time ranges in~\eqref{eq:main}, without entering those constants. A real nonrational $\rho\in(0,1/2)$ is covered by choosing a rational $\rho'\in(\rho,1/2)$ and weakening its estimate.

The proof uses decay rates strictly below $1/2$: the slowest linear ratio layer and the discretization remainder both have half-rate scale. The strict choice leaves room for the scalar comparison estimates; no sharpness or endpoint obstruction is asserted.

The constants are not asserted to be small or practically computable within a prescribed cost. The power exponent $\eta$ is conservative and is not claimed optimal. There is no claim of the endpoint $\rho=1/2$, varying dimension or coefficients, extra blocks, complex phases or generic perturbations. The condition $\omega\to0$ selects the transition family; it is not needed for the error to vanish within the fixed admissible gap window. That vanishing follows from $m_0\to\infty$ and $\varepsilon\to0$. Neither limit is used in the finite estimate~\eqref{eq:main}, once its pointwise conditions hold. In particular, no assertion is made that $m_0\to\infty$ is necessary in every block configuration, including the all-singleton case.

The matrix and reference norms are bounded by a fixed $B$ chosen in~\eqref{eq:B}; Lemma~\ref{lem:energy} supplies the matrix bound. Consequently the absolute difference between
\[
 m\norm{\Delta^m(I+N_0)-I}^2
 \quad\hbox{and}\quad \norm{\Zref_{dL}(\log m-T)}^2
\]
is at most $2B$ times the error in~\eqref{eq:main}. This gives the same modulus for the corresponding unitary-invariant observable.

%% file: sections/background.tex
\section{Discrete bounds and effective disconnected entry}\label{sec:background}

Put $Q_m=m+1$ and $Z_m=\sqrt{Q_m}N_m$. We first obtain a uniform bound for these rescaled iterates. We then introduce relative coordinates and prove effective entry of the disconnected background. Throughout, an effective constant means one given by a terminating procedure, as specified in Appendix~\ref{app:effectivity}.

\subsection{Energy and local normal form}

\begin{lemma}[Uniform rescaled bound]\label{lem:energy}
Suppose $E_0=\norm{N_0}^2\le\overline E$. Set
\[
 d_n^2=\frac{n(n^2-1)}{12},\qquad
 \kappa=\frac1{8d_n^2(n+\overline E)},\qquad
 C_E=\max(\overline E,1/\kappa).
\]
Then $E_m\le C_E/Q_m$ and
\begin{equation}\label{eq:energy-tail}
 \sum_{m\ge M}E_m^{3/2}\le\frac{2\sqrt{E_M}}\kappa.
\end{equation}
For the initial family with both weak entries in $[-1,1]$, take $\overline E=n-1$. Fix once and for all an integer $B\ge1$ with
\begin{equation}\label{eq:B}
 B^2\ge\max\left(C_E,\norm{W_n}^2\right),\qquad
 \norm{W_n}^2=\frac{2n(n^2-1)}3.
\end{equation}
Thus $\norm{Z_m}\le B$, uniformly in those entries.
\end{lemma}

\begin{proof}
We rederive the energy estimate recalled in~\cite[Section 3, proof-basis discussion]{Separated}, with an effective coercivity constant. Write $I+N=UP_N$ with $P_N=|I+N|>0$. Direct multiplication of the half Aluthge transform gives the exact identity
\[
 E-E^+=\tfrac12\norm{P_N-U^TP_NU}^2.
\]
If $a_0=\lambda_{\min}(P_N)$ and $b_0=\norm{P_N}_{\rm op}$, the Sylvester identity for the difference of the squares of $P_N$ and $U^TP_NU$ gives
\begin{equation}\label{eq:decrement}
 \frac{\norm{\CC(N)}^2}{8b_0^2}
 \le E-E^+\le\frac{\norm{\CC(N)}^2}{8a_0^2}.
\end{equation}
For $D_n=\diag(1,\ldots,n)-(n+1)I/2$,
\[
 \tr(D_n\CC(N))=\sum_{i<j}(j-i)|N_{ij}|^2\ge E,
 \qquad \norm{D_n}=d_n.
\]
Since $b_0^2\le n+\overline E$, we obtain $E-E^+\ge\kappa E^2$. Reciprocal-energy telescoping proves the stated upper bound; zero energy is harmless. Also
$\sqrt E-\sqrt{E^+}\ge\kappa E^{3/2}/2$, which proves~\eqref{eq:energy-tail}. The family has energy at most $n-3+1+1=n-1$.
\end{proof}

\begin{lemma}[Matrix and relative local forms]\label{lem:normalform}
For $t$ near zero define $M_t(Z)=\sqrt{1+t^2}\T(tZ)/t$, with its removable value $M_0(Z)=Z$. On a fixed norm ball,
\begin{equation}\label{eq:normalform}
 M_t(Z)=Z+t^2\GG(Z)+t^3\mathcal R(t,Z),
\end{equation}
with effectively bounded remainders and any fixed finite list of derivatives. In particular,
\begin{equation}\label{eq:discrete-G}
 Z_{m+1}=Z_m+Q_m^{-1}\GG(Z_m)
                 +Q_m^{-3/2}\mathcal R(Q_m^{-1/2},Z_m).
\end{equation}
The exact first-link multiplier gives the uniform logarithmic expansion
\begin{equation}\label{eq:log-normal}
 2\log\frac{(M_t(Z))_{i,i+1}}{Z_{i,i+1}}
 =t^2\left[1+\frac{\CC_{ii}(Z)-\CC_{i+1,i+1}(Z)}8\right]+O(t^3),
\end{equation}
where the ratio is interpreted by its positive multiplier, including at a zero first link.
\end{lemma}

\begin{proof}
We use the commuting upper-root reduction recalled in~\cite[Section 3, proof-basis discussion]{Separated}. Let $h_t=(I+tZ)^{1/2}$ be the finite upper binomial polynomial and put $B_t=R(tZ)h_t^{-1}$. For $Y_t=h_t^{-T}|I+tZ|h_t^{-1}=B_t^TB_t$, squaring the positive factor gives
\[
 Y_t(h_th_t^T)Y_t=h_t^Th_t,\qquad
 h_t^Th_t-h_th_t^T=\tfrac14t^2\CC(Z)+O(t^3).
\]
Comparing coefficients first at order $t$ and then at order $t^2$ yields
\[
 B_t^TB_t=I+\tfrac18t^2\CC(Z)+O(t^3).
\]
As $B_t$ is upper triangular with positive diagonal, it has no linear term and its quadratic term is $\up\CC(Z)/8$. Since $h_t$ commutes with $Z$, conjugation by $B_t$ is the same as conjugation by $R(tZ)$. This proves~\eqref{eq:normalform}. The exact formula
\begin{equation}\label{eq:first-multiplier}
 (\T(N))_{i,i+1}=N_{i,i+1}\frac{R_{ii}}{R_{i+1,i+1}}
\end{equation}
proves~\eqref{eq:log-normal}. No small first link appears in its remainder bound. For example, choose $|t|\norm Z\le1/16$; the positive root stays a fixed distance from singularity. Its differentiated defining equations give the effective bounds in Appendix~\ref{app:effectivity}.
\end{proof}

\subsection{Relative coordinates and their stable linear part}

For first links $x_i$ define
\[
 \Pi_{ij}=\prod_{i\le k<j}x_k,\qquad
 Z_{ij}=r_{ij}\Pi_{ij},\qquad r_{i,i+1}=1,
 \qquad \sigma_{ij}=B^{j-i-1}r_{ij}\quad(j-i\ge2).
\]
Write $S=\sum_{j-i\ge2}|\sigma_{ij}|$. Positive first links make this an ordinary change of coordinates. Its useful extension to zero cuts is part of the next lemma.

\begin{lemma}[Path division and transverse equation]\label{lem:ratios}
The ratio map induced by $M_t$ extends jointly analytically when any collection of first links is zero. On $|x_i|\le B$, $|r_{ij}|\le1$, for an effectively small fixed $|t|$, it has the form
\begin{equation}\label{eq:relative-map}
 \sigma^+=\sigma+t^2\mathcal H(x,\sigma)+t^3\mathcal E(t,x,\sigma),
\end{equation}
with effectively bounded derivatives. For the cubic field $\GG$ the unweighted ratio equation is
\begin{align}\label{eq:ratio-equation}
 \overline c_{ik}&=\sum_{l<i}r_{li}r_{lk}\Pi_{li}^2
                     -\sum_{l>k}r_{il}r_{kl}\Pi_{kl}^2,\notag\\
 r'_{ij}&=-\frac{j-i-1}{2}r_{ij}
       +\frac18\sum_{i<k<j}
           (\overline c_{ik}r_{kj}-r_{ik}\overline c_{kj}).
\end{align}
Its linear part at distance $\ell=j-i\ge2$ is
\begin{equation}\label{eq:layer}
 (L_\ell r)_{ij}=-\frac{\ell-1}{2}r_{ij}
 +\frac{x_{i-1}^2r_{i-1,j-1}+x_j^2r_{i+1,j+1}
                  -(x_i^2+x_{j-1}^2)r_{ij}}8,
\end{equation}
where out-of-range terms are absent. Its off-diagonal entries are nonnegative (the matrix is Metzler), and its column sums are at most $-(\ell-1)/2$. The weighted nonlinear part satisfies
\begin{equation}\label{eq:nonlinear}
 \norm{\mathcal H-L\sigma}_1\le B^2S^2+\frac{B^2}{2}S^3.
\end{equation}
\end{lemma}

\begin{proof}
If $x_k=0$, the parameterized $Z$ has a zero whole cut. The positive root and Cholesky map preserve block diagonal matrices, so $(M_t(Z))_{ij}$ vanishes whenever any $x_k=0$ between $i$ and $j$. Successive analytic division gives a joint factor $\Pi_{ij}$. Division by one coordinate preserves vanishing on the other coordinate planes by continuity from their dense parts. The first-link multipliers
$b_i(t,Z)=\sqrt{1+t^2}R_{ii}(tZ)/R_{i+1,i+1}(tZ)$
are positive and analytic, with value one at $t=0$. Therefore
\[
 r^+_{ij}=\frac{(M_t(Z))_{ij}/\Pi_{ij}}{\prod_{i\le k<j}b_k(t,Z)}
\]
is analytic at all zero-coordinate intersections. This is division of the map before estimating a remainder. On the indicated box take, for example, $|t|\le(16nB^{n-1})^{-1}$ and shrink effectively if needed. This bounds the matrix arguments and keeps every multiplier positive. Appendix~\ref{app:effectivity} then supplies the remainder bounds in~\eqref{eq:relative-map}.

Multiplication gives the first identity in~\eqref{eq:ratio-equation} for $\overline c_{ik}=\CC_{ik}/\Pi_{ik}$. Differentiating $Z_{ij}/\Pi_{ij}$ cancels the diagonal commutator terms by telescoping along the path and leaves the second identity. It is polynomial after cancellation, so remains valid at zero links. Its linear terms give~\eqref{eq:layer}. A source $(i,j)$ sends gains with coefficients $x_i^2/8$ and $x_{j-1}^2/8$ to its two available neighbors; these cancel at most the two losses in its column. Missing boundary recipients only decrease the column sum. Distance weights do not change this operator.

For completeness, the nonlinear count has no hidden dimension factor. A typical ordered triple is $(r_{li},r_{lk},r_{kj})$ with $l<i<k<j$. Its weighted coefficient is
$B^{2-2(i-l)}\Pi_{li}^2\le B^2$. The four structural types are
\[
 (r_{li},r_{lk},r_{kj}),\quad(r_{il},r_{kl},r_{kj}),\quad
 (r_{ik},r_{lk},r_{lj}),\quad(r_{ik},r_{kl},r_{jl}).
\]
Their index conditions are respectively $l<i<k<j$; $i<k<j$, $l>k$; $i<k<j$, $l<k$; and $i<k<j<l$. In each triple one factor is necessarily nonadjacent and the other two are the only possible adjacent factors. If both are adjacent, the term is already in~\eqref{eq:layer}. If exactly one is adjacent, either choice gives a sub-sum of the ordered-pair sum $S^2$: the remaining two intervals uniquely determine all endpoints and the omitted adjacent interval. If neither is adjacent, the ordered triple similarly determines the indices and gives a sub-sum of $S^3$. All four weighted coefficients have the same upper bound $B^2$. There are at most eight pair sums and four triple sums before the factor $1/8$, proving~\eqref{eq:nonlinear}.
\end{proof}

\subsection{The disconnected discrete background}

\begin{lemma}[Effective internal entry]\label{lem:background}
For the disconnected initial matrix $J_p\oplus J_q\oplus J_r$, the rescaled discrete iterates tend to $P$. In first-link and weighted internal-ratio coordinates, for every rational $0<s<1/2$ there are effectively determined $A_0,M_{\mathrm{bg}}$ such that their distance from the core is at most $A_0Q_m^{-s}$ for $m\ge M_{\mathrm{bg}}$.
\end{lemma}

\begin{proof}
It suffices first to prove convergence for a size-$k$ block, $k\ge2$. Set
\[
 d_i=i(k-i),\quad S_k=\sum_i d_i=\frac{k(k^2-1)}6,\quad
 H_k=\diag(k-1,k-3,\ldots,1-k),
\]
and write $E=\norm N^2$, $B_{\rm wt}(N)=\sum_{i<j}(j-i)|N_{ij}|^2$. All first links stay positive by~\eqref{eq:first-multiplier}, so
\[
 h(N)=\frac{\prod_iN_{i,i+1}^{2d_i}}{E^{S_k}}\in(0,1].
\]
For $A=N/\sqrt E$, the normal form and the energy identity give
\begin{equation}\label{eq:flag}
 \begin{gathered}
 \log h(N_{m+1})-\log h(N_m)=E_m g(A_m)+O(E_m^{3/2}),\\
 g(A)=\frac{S_k\norm{\CC(A)}^2-2B_{\rm wt}(A)}8\ge0.
 \end{gathered}
\end{equation}
Indeed, $\log R_{ii}=\CC_{ii}/16+O(\norm N^3)$,
$E^+-E=-\norm{\CC(N)}^2/8+O(\norm N^5)$, and
$\tr(H_k\CC(N))=-2B_{\rm wt}(N)$. Since $\norm{H_k}^2=2S_k$ and $B_{\rm wt}(A)\ge1$, Cauchy--Schwarz proves the sign in~\eqref{eq:flag}. The summable error from~\eqref{eq:energy-tail}, together with $\log h\le0$, yields $\sum_mE_mg(A_m)<\infty$.

We spell out the continuity step. On a fixed norm ball,
$\norm{(I+N)^{-1}}\le\sum_{j=0}^{k-1}\norm N^j$.
Thus~\eqref{eq:decrement} gives $E-E^+\le C E^2$. At large $m$, $E^+\ge E/2$ and the reciprocal increments are bounded above. For a nonzero block, $E_m$ is therefore bounded below as well as above by positive multiples of $Q_m^{-1}$; in particular $\sum E_m=\infty$. Also $\norm{A_{m+1}-A_m}\le C E_m$ by the cubic form. The polynomial $g$ is Lipschitz on the unit sphere. If $g(A_m)\ge\zeta>0$ infinitely often, it can drop below $\zeta/2$ only after a fixed positive amount of accumulated energy. Disjoint such intervals, or a final infinite interval, contradict $\sum E_mg(A_m)<\infty$. Hence $g(A_m)\to0$.

Equality $g(A)=0$ forces $B_{\rm wt}(A)=1$ and $\CC(A)=-H_k/S_k$. The first condition removes higher entries; the second fixes the positive first links to $\sqrt{d_i/S_k}$. Thus the only accumulation point is $W_k/\sqrt{4S_k}$. Moreover,
\[
 E_{m+1}^{-1}-E_m^{-1}=\norm{\CC(A_m)}^2/8+O(\sqrt{E_m})
                 \longrightarrow 1/(4S_k).
\]
Cesaro averaging proves $Q_mE_m\to4S_k$, and hence $Z_m\to W_k$. A singleton is identically zero.

For the effective rate, work near $W_k$ with first-link displacement and weighted internal ratios. Put $D=\diag(d_i)$ and let $K_k$ have diagonal one and neighboring entries $-1/2$. The first-link Jacobian is
$J=-D^{1/2}K_kD^{1/2}$. Since $K_kd=\boldsymbol1$, it has the positive eigenvector $\sqrt d$ with eigenvalue $-1$. More explicitly,
\begin{equation}\label{eq:ground-state}
 z^T(-J-I)z=\frac12\sum_{i=1}^{k-2}d_id_{i+1}
 \left(\frac{z_i}{\sqrt{d_i}}-\frac{z_{i+1}}{\sqrt{d_{i+1}}}\right)^2\ge0.
\end{equation}
There is no linear higher-to-first term, as higher entries enter $\CC_{ii}$ through squares, and no first-to-higher term, as the bidiagonal space is invariant for $\GG$. By Lemma~\ref{lem:ratios}, the remaining linear blocks contract in $\ell^1$ at rate at least $1/2$.

Consequently, for the hybrid coordinate norm $\mathfrak e_m=\norm{x_m-w}_2+\sum|\sigma_{ij,m}|$, an effective neighborhood and threshold give
\begin{equation}\label{eq:local-bg}
 \mathfrak e_{m+1}\le(1-1/(2Q_m))\mathfrak e_m
                    +K_0\mathfrak e_m^2/Q_m+C_{\rm bg}Q_m^{-3/2}.
\end{equation}
Choose $s<a<1/2$ rational, a rational radius $\delta_0$ with $K_0\delta_0\le1/2-a$, and $Q$ so large that $C_{\rm bg}/\sqrt Q\le a\delta_0/2$ and the scalar majorant is increasing on $[0,\delta_0]$. The ball is invariant. Enumerate exact algebraic background iterates beyond that threshold until $\mathfrak e<\delta_0/2$ is certified. The convergence just proved ensures termination. This search, not an unspecified entry time, is the effective global step.

Finally, for $a>s>0$ the scalar induction
\begin{equation}\label{eq:scalar}
 \begin{gathered}
 u_{m+1}\le(1-a/Q_m)u_m+C Q_m^{-1-s}
 \quad\Longrightarrow\quad u_m\le A Q_m^{-s},\\
 A\ge\max(u_NQ_N^s,C/(a-s)),
 \end{gathered}
\end{equation}
uses $(1+1/Q)^{-s}\ge1-s/Q$. Apply it to~\eqref{eq:local-bg}, since $Q^{-3/2}\le Q^{-1-s}$, and sum the finitely many block norms. The empty singleton coordinates contribute zero.
\end{proof}

\begin{remark}[An evaluated small block]\label{rem:two-block}
For $N=xE_{12}$,
\[
 |I+N|=\frac1{\sqrt{4+x^2}}
 \begin{pmatrix}2&x\\x&2+x^2\end{pmatrix},\qquad
 x^+=\frac{2x}{\sqrt{4+x^2}}.
\]
Starting at $J_2$ gives $x_m=2/\sqrt{m+4}$ and
$0\le2-\sqrt{Q_m}x_m\le3/Q_m$. In this block the local entry test can therefore use $Q\ge6/\delta_0$. This faster special background rate is not an endpoint improvement for Theorem~\ref{thm:main}.
\end{remark}

%% file: sections/entry.tex
\section{Relative entry of the actual prefixes}\label{sec:entry}

Temporarily regard the two weak entries $\delta_1,\delta_2$ as independent parameters, with all internal initial first links equal to one. The cuts are $c_1=p$ and $c_2=p+q$. Let $K=K_n$ be the $(n-1)$-dimensional matrix with diagonal one and neighboring entries $-1/2$, and write $\norm y_{K^{-1}}=(y^TK^{-1}y)^{1/2}$. It is positive definite, with extreme eigenvalues
\begin{equation}\label{eq:spectral-K}
 \lambda=1-\cos(\pi/n),\qquad \Lambda=1+\cos(\pi/n)<2.
\end{equation}
Rational estimates $\lambda\ge1/n^2$ and $\Lambda\le2$ suffice for all constant constructions.

Let $\mathfrak a_M(\delta)$ be the squared-link logarithmic calibration vector. At an internal link its coordinate is
$\log((Z_M)_{i,i+1}^2/(W_k)_{j,j+1}^2)$, with the corresponding block index $j$. At cut $c_j$ it is
\begin{equation}\label{eq:cal-vector}
 \log\frac{(Z_M)_{c_j,c_j+1}^2}{C_j^2\delta_j^2Q_M^{2\gamma_j}}.
\end{equation}
The positive multiplier after dividing out $\delta_j$ defines this coordinate at zero parameters. We prove an effective bound for $S_M+\norm{\mathfrak a_M}_{K^{-1}}$, first at zero parameters and then on the positive family.

\subsection{The cut-degree filtration}\label{subsec:filtration}

Partition higher intervals according to which of the cuts they cross: class $0$, adjacent classes $1,2$, and outer class $12$. At both zero cuts, the matrix itself is the disconnected background and is independent of every cross-class ratio. The ratio map, however, retains the relevant derivatives.

Each full adjacent coefficient contains its joining component, fixed at one, together with the higher-coordinate variables. Thus constant, linear and bilinear describe dependence on those remaining variables.

\begin{lemma}[Global triangularity of the zero-cut recurrence]\label{lem:filtration}
At $x_{c_1}=x_{c_2}=0$, the exact ratio update is affine linear in each adjacent class. It is linear in the outer class and polynomial of degree at most one in each of the two full adjacent coefficient vectors. In nonadjacent coordinates, the outer forcing can therefore be constant, linear or bilinear in lower classes. All coefficients depend only on the internal background and $t$. These statements hold for arbitrary finite cross-ratio values, without a smallness hypothesis.
\end{lemma}

\begin{proof}
Write the input in cut degrees as
\[
 Z=Z_0+x_{c_1}Z_1+x_{c_2}Z_2+x_{c_1}x_{c_2}Z_{12}.
\]
The first and mixed coefficients of its analytic image under $M_t$ are respectively
\[
 DM_t(Z_0)[Z_1],\qquad
 DM_t(Z_0)[Z_{12}]+D^2M_t(Z_0)[Z_1,Z_2].
\]
Take the coefficient of $x_{c_1}$ in an output crossing cut $1$, with the other cut zero. The input matrix has terms of cut degrees $(0,0),(1,0),(0,1),(1,1)$. The selected coefficient contains exactly one $(1,0)$ entry and any number of internal entries. Hence it is linear in that full adjacent coefficient, including its joining component fixed at one. The same holds for cut $2$.

The coefficient of $x_{c_1}x_{c_2}$ contains either one outer entry or one entry from each adjacent class, with internal factors. It cannot contain an outer entry times an adjacent entry, or two entries from the same adjacent class. These degree statements hold for analytic root, Cholesky and inverse factors: expand at the block diagonal matrix, or differentiate their defining equations through the selected cut degree. The denominator in the ratio map of Lemma~\ref{lem:ratios}, evaluated at the zero cuts after division, depends only on the internal matrix, by the first-link multiplier identity~\eqref{eq:first-multiplier} at the block-diagonal input. It does not alter the degree statement. Extraction uses finitely many derivatives, so its polynomial dependence on cross coordinates is exact and global, even though a full neighborhood for a nonzero cut could depend on their size.
\end{proof}

At the limiting core, the layer operator~\eqref{eq:layer} respects this filtration. A source containing a cut absent from the target is multiplied by the square of that cut link, which vanishes. Hence every surviving source crosses a subset of the target's cuts. A diagonal class block is Metzler, with column sums at most $-1/2$: restriction removes only nonnegative recipients from a full column. Its Euler map has $\ell^1$ norm at most $1-1/(2Q)$ once its diagonal is nonnegative.

The small case $(p,q,r)=(1,1,2)$ shows why linear lower forcing must not be omitted. At first links $(0,0,2)$, the operator in the order $(r_{24},r_{13},r_{14})$ is
\begin{equation}\label{eq:worked-layer}
 \begin{pmatrix}-1&0&0\\[1pt]1/2&-1/2&0\\[1pt]0&0&-3/2\end{pmatrix}.
\end{equation}
Rows are targets and columns are sources in this coordinate order. The coefficient $1/2=x_3^2/8$ comes from the internal link of the size-two block. Here $r_{24}$ is adjacent and the other two are outer. In particular, a singleton middle block does not remove the mixed coordinate.

\begin{lemma}[Effective zero-cut entry]\label{lem:zero-entry}
For every rational $0<\rho<1/2$, there are effectively determined $A,N_{\rm z}$ such that the removable zero-parameter ratios satisfy
\begin{equation}\label{eq:zero-entry}
 S_M^0\le A Q_M^{-\rho},\qquad M\ge N_{\rm z}.
\end{equation}
\end{lemma}

\begin{proof}
Choose $s_0=(\rho+1/2)/2$. Let $y_m$ denote the internal coordinates and $y_*$ the core coordinates. Lemma~\ref{lem:background} gives
$\norm{y_m-y_*}\le A_0Q_m^{-s_0}$ beyond an effective index. Let $U_1,U_2,U_{12}$ denote the weighted $\ell^1$ norms in the three cross classes. Lemma~\ref{lem:filtration}, the relative form~\eqref{eq:relative-map} and the diagonal class contraction give, for an effective common constant $C_{\rm z}$ and $Q=Q_m$,
\begin{align}\label{eq:adj-rec}
 U_{j,m+1}&\le\left[1-\frac1{2Q}+\frac{C_{\rm z}(\norm{y_m-y_*}+Q^{-1/2})}{Q}\right]U_{j,m}
       +\frac{C_{\rm z}(\norm{y_m-y_*}+Q^{-1/2})}{Q},\quad j=1,2,\\
 U_{12,m+1}&\le\left[1-\frac1{2Q}+\frac{C_{\rm z}(\norm{y_m-y_*}+Q^{-1/2})}{Q}\right]U_{12,m}\notag\\
 &\quad+\frac{C_{\rm z}}{Q}(\norm{y_m-y_*}+U_{1,m}+U_{2,m}+U_{1,m}U_{2,m})\notag\\
 &\quad+\frac{C_{\rm z}}{Q^{3/2}}(1+U_{1,m}+U_{2,m}+U_{1,m}U_{2,m}).\label{eq:mixed-rec}
\end{align}
For the coefficient bounds, write $\pi_{\ge2}$ for projection onto higher superdiagonals, and let $E_{c_j}$ be the pure joining direction. The relevant identities are
\[
\begin{aligned}
 M_t&=\mathrm{id}+t^2\GG+t^3\mathcal R_t,\\
 DM_t&=I+t^2D\GG+t^3D\mathcal R_t,\qquad
 D^2M_t=t^2D^2\GG+t^3D^2\mathcal R_t,\\
 \pi_{\ge2}D\GG(P)[E_{c_j}]&=0,\qquad
 \pi_{\ge2}D^2\GG(P)[E_{c_1},E_{c_2}]=0.
\end{aligned}
\]
The last line differentiates the invariance of the bidiagonal space only in its pure joining directions. The identity map neither mixes cut classes nor contributes a second derivative. Thus every cross-class or bilinear coefficient has the common factor $t^2=Q^{-1}$; its cubic constant term in a higher output vanishes at the core. The internal-only denominator just noted preserves these conclusions.

To justify constants independent of the unknown $U_j$, extract the constant, linear and bilinear coefficients by evaluations or derivatives at zero and unit cross coordinates. They are analytic algebraic functions of the internal coordinates and $t$. On a compact internal neighborhood, their expansions begin with the identity plus $t^2$ times the cubic ratio generator, followed by $t^3$ remainders. At the core the cubic constant terms vanish, since the bidiagonal space is invariant. In a term of cut degree one there is exactly one crossing factor. Its joining-link contribution to a higher output vanishes after collecting the cubic terms at the bidiagonal core; perturbing the internal coordinates therefore costs $O(\norm{y_m-y_*})$. The discrete $t^3$ remainder contributes $O(Q^{-1/2})$ to that coefficient after the common $t^2=Q^{-1}$ factor is removed. The coefficient of a lower-class ratio need not vanish at the core: the $1/2$ entry in~\eqref{eq:worked-layer} is an example. A bounded such coefficient produces the $C_{\rm z}(U_{1,m}+U_{2,m})/Q$ forcing in~\eqref{eq:mixed-rec}. Bounded internal derivatives and the bilinear coefficient give the remaining displayed terms. The compact bound is used only for coefficient extraction, not to assume bounded cross trajectories.

Increase an effective index $N_{\rm z}$ until
$C_{\rm z}(A_0Q^{-s_0}+Q^{-1/2})\le1/2-s_0$ for all $Q\ge Q_{N_{\rm z}}$.
The scalar diagonal factor is then at most $1-s_0/Q$. Induction~\eqref{eq:scalar}, with exponent $\rho<s_0$, first gives $U_{j,m}\le A_jQ_m^{-\rho}$ for $j=1,2$. The finite initial values at $N_{\rm z}$ are computable by exact cut jets, or bounded by~\eqref{eq:finite-ratio} with Lemmas~\ref{lem:jets} and~\ref{lem:multipliers}. Those lemmas use energy decay, not the present zero-cut entry result. Substituting these bounds into~\eqref{eq:mixed-rec} makes its forcing at most $C'Q^{-1-\rho}$. A second application of the same induction gives $U_{12,m}\le A_{12}Q_m^{-\rho}$. Combining internal and cross classes proves~\eqref{eq:zero-entry}. Empty classes cause no difficulty.
\end{proof}

\input{sections/polynomial-prefix}

\subsection{Exact face calibration}

For two disconnected sizes $u,v$, let $d_M$ be the derivative of the joining first link with respect to its initial joining entry at zero, and let $a_i(M)$ be the internal unscaled first links. Assign weights $\vartheta_i=i/u$ on the left and $\vartheta_{u+j}=(v-j)/v$ on the right. Telescoping~\eqref{eq:first-multiplier} and using determinant one of each background Cholesky block gives the exact face-product identity recalled in~\cite[Section 3, proof-basis discussion, and proof of Lemma 4.2]{Separated}
\begin{equation}\label{eq:face-product}
 d_M\prod_{\rm internal}a_i(M)^{\vartheta_i}=1.
\end{equation}
Indeed, the weighted left sum of diagonal logarithms is $-\log R_{uu}$ and the right sum is $\log R_{u+1,u+1}$; the joining derivative cancels their sum. Initially every factor is one. A singleton contributes an empty product, so the same proof covers both boundaries.

For this paragraph put $\gamma_{u,v}=(u+v)/4$. Since $\sum\vartheta_i=(u+v-2)/2=2\gamma_{u,v}-1$, scaling $z_i=\sqrt{Q_M}a_i(M)$ yields
\begin{equation}\label{eq:face-scaled}
 \frac{\sqrt{Q_M}d_M}{\calC uv\,Q_M^{\gamma_{u,v}}}
       =\prod_{\rm internal}(z_i/w_i)^{-\vartheta_i}.
\end{equation}
Here $w_i$ are the appropriate core links. Pairing their symmetric values $2\sqrt{i(k-i)}$ gives
$\prod w_i^{\vartheta_i}=[2^{k-1}(k-1)!]^{1/2}$ on each block, proving the constant in~\eqref{eq:face-scaled}. The third disconnected block does not affect this identity. Taking squared-link logarithms makes each cut calibration error a fixed weighted sum of internal log errors. Lemma~\ref{lem:background} therefore bounds $\norm{\mathfrak a_M(0)}_{K^{-1}}$ by $AQ_M^{-\rho}$.

\begin{proposition}[Relative prefix entry]\label{prop:entry}
For every rational $0<\rho<1/2$, effective constants $A,N_{\rm z}$ and an integer $k_{\rm pref}$ satisfy
\begin{equation}\label{eq:entry}
 S_M(\delta)+\norm{\mathfrak a_M(\delta)}_{K^{-1}}
       \le A Q_M^{-\rho}+AQ_M^{k_{\rm pref}}(\delta_1^2+\delta_2^2),\qquad M\ge N_{\rm z}.
\end{equation}
They depend on the fixed block sizes and $\rho$, not the relative sizes or ordering of the weak parameters.
\end{proposition}

\begin{proof}
Combine Lemmas~\ref{lem:zero-entry} and~\ref{lem:finite-prefix} with~\eqref{eq:face-scaled}, increasing $A,N_{\rm z}$ to a common choice. The finite values used in Lemma~\ref{lem:zero-entry} can alternatively be bounded using~\eqref{eq:finite-ratio} at zero, so there is no additional infinite search for the cross classes.
\end{proof}

%% file: sections/polynomial-prefix.tex
\subsection{Polynomial control of a finite prefix}\label{subsec:polynomial}

The improvement over the logarithmic estimate in the preceding edition is here. A fixed Lipschitz bound for every step would give exponential growth in $M$. Instead, the quadratic part of $\T$ vanishes, while the orbit has energy $O(1/m)$. Thus one-step variational growth is $1+O(1/m)$, whose product is polynomial. We need the estimate on the whole signed parameter square: analyticity at each fixed prefix alone would not justify a growing prefix.

\begin{lemma}[Polynomial matrix jets]\label{lem:jets}
There are effective integers $D_{\rm jet},U\ge1$ and rational $A_X\ge1$ such that
\begin{equation}\label{eq:matrix-jets}
 \sup_{\delta\in[-1,1]^2}\norm{D_\delta^kN_M(\delta)}
       \le A_XQ_M^U,\qquad 0\le k\le4.
\end{equation}
Derivative norms are induced multilinear norms on the Euclidean parameter space and Frobenius matrix space.
\end{lemma}
\begin{proof}
Energy monotonicity in Lemma~\ref{lem:energy} gives $\norm{N_m}\le\sqrt{n-1}$. Put $B_0=\lceil\sqrt{n-1}\rceil$ and $\Sigma_{\rm inv}=\sum_{j=0}^{n-1}B_0^j$. On the compact convex ball $\norm N\le B_0$, the inverse polynomial for $I+N$ gives
\[
 \Sigma_{\rm inv}^{-1}I\le |I+N|\le(1+B_0)I,\quad
 \norm{R^{-1}}_{\rm op}\le\sqrt{\Sigma_{\rm inv}},\quad R_{ii}\ge \Sigma_{\rm inv}^{-1}.
\]
The last assertion follows because $1/R_{ii}$ is a diagonal entry of $R^{-1}$. Positive root, Cholesky and inverse are analytic on a neighborhood of this ball. Appendix~\ref{app:effectivity} constructs bounds for their required derivatives using these explicit margins.

To see the needed tangency directly, differentiate $P(t)^2=(I+tN)^T(I+tN)$ at zero. Then $P'(0)=(N+N^T)/2$ and the upper Cholesky derivative is $R'(0)=N/2$. Hence
\[
 \T(tN)=tN+\tfrac12t^2[N,N]+O(t^3)=tN+O(t^3).
\]
Polarization gives $D\T(0)=I$ and $D^2\T(0)=0$. If $H_3$ bounds $\norm{D^3\T}$ on the ball, Taylor's integral formula yields
\begin{equation}\label{eq:near-identity-derivative}
 \norm{D\T(N_m)}\le1+\frac{a_{\rm der}}{Q_m},\qquad
 a_{\rm der}=H_3C_E/2.
\end{equation}
Choose rational $J_{\rm der}\ge1$ bounding $D^j\T$, $2\le j\le4$, on the same ball. With $Y_k(m)=\sup_\delta\norm{D_\delta^kN_m}$ and $Q=Q_m$, the chain rule gives
\begin{align}\label{eq:jet-recursions}
 Y_1^+&\le(1+a_{\rm der}/Q)Y_1,\notag\\
 Y_2^+&\le(1+a_{\rm der}/Q)Y_2+J_{\rm der}Y_1^2,\notag\\
 Y_3^+&\le(1+a_{\rm der}/Q)Y_3+J_{\rm der}(3Y_1Y_2+Y_1^3),\\
 Y_4^+&\le(1+a_{\rm der}/Q)Y_4
       +J_{\rm der}(4Y_1Y_3+3Y_2^2+6Y_1^2Y_2+Y_1^4).\notag
\end{align}
The initial values are $Y_1(0)=1$ and $Y_k(0)=0$ for $k\ge2$. These are full operator-norm estimates; the coefficients count partitions of derivative arguments.

Choose an integer $D_{\rm jet}\ge\lceil a_{\rm der}\rceil+2$ and set $s_k=kD_{\rm jet}-1$. Take $A_1=1$ and
\begin{align*}
 A_2&=\max\{1,J_{\rm der}A_1^2/(s_2-a_{\rm der})\},\\
 A_3&=\max\{1,J_{\rm der}(3A_1A_2+A_1^3)/(s_3-a_{\rm der})\},\\
 A_4&=\max\{1,J_{\rm der}(4A_1A_3+3A_2^2+6A_1^2A_2+A_1^4)/(s_4-a_{\rm der})\}.
\end{align*}
Simultaneous induction gives $Y_k(m)\le A_kQ_m^{s_k}$. Indeed, every source product in line $k$ of~\eqref{eq:jet-recursions} has exponent at most $s_k-1$. The inequality $(Q+1)^{s_k}\ge Q^{s_k}+s_kQ^{s_k-1}$ leaves $(s_k-a_{\rm der})A_kQ^{s_k-1}$ to pay that source. In line one the source is zero and $s_1>a_{\rm der}$. Now use $U=4D_{\rm jet}$ and $A_X=\max(1,B_0,A_1,A_2,A_3,A_4)$. Each finite iterate is analytic on a neighborhood of the signed square, including its boundary.
\end{proof}

\begin{lemma}[Polynomial positive multipliers]\label{lem:multipliers}
Let $f_{i,M}$ be the positive multiplier of the initial first link in $(N_M)_{i,i+1}$, defined also at a zero initial link by the product in~\eqref{eq:first-multiplier}. There are an effective integer $b_{\rm mult}\ge1$ and rational $c_0=2^{-2b_{\rm mult}}>0$ such that
\begin{equation}\label{eq:multiplier-lower}
 f_{i,M}(\delta)\ge c_0Q_M^{-b_{\rm mult}},\qquad\delta\in[-1,1]^2.
\end{equation}
\end{lemma}
\begin{proof}
Put $\ell_i(N)=\log(R_{ii}/R_{i+1,i+1})$. The derivative $R'(0)=N/2$ has zero diagonal, so $\ell_i(0)=D\ell_i(0)=0$. Choose a rational $L_\ell\ge1$ bounding half its second-derivative norm on the energy ball. Then $|\ell_i(N)|\le L_\ell\norm N^2$. With an integer $b_{\rm mult}\ge L_\ell C_E$, energy decay and the harmonic sum give
\[
 f_{i,M}=\exp\left(\sum_{m<M}\ell_i(N_m)\right)
 \ge e^{-b_{\rm mult}}Q_M^{-b_{\rm mult}}
 \ge2^{-2b_{\rm mult}}Q_M^{-b_{\rm mult}}.
\]
This bounds the multiplier itself, with no inverse joining entry or exponent gap. The last step uses $e<4$.
\end{proof}

\begin{lemma}[Polynomial relative finite-prefix bound]\label{lem:finite-prefix}
There are effective rational $A_{\rm par}\ge1$ and an integer $k_{\rm pref}\ge1$, independent of $M$, such that
\begin{align}\label{eq:finite-prefix}
 S_M(\delta)+\norm{\mathfrak a_M(\delta)-\mathfrak a_M(0)}_{K^{-1}}
 \le S_M^0+A_{\rm par}Q_M^{k_{\rm pref}}(\delta_1^2+\delta_2^2)
\end{align}
on the entire signed square.
\end{lemma}
\begin{proof}
If $[i,j)$ crosses the cut set $\mathcal I$, zero whole-cut invariance gives
\[
 (N_M)_{ij}=\prod_{a\in\mathcal I}\delta_a\,g_{ij,M}(\delta),\qquad
 g_{ij,M}=\int_{[0,1]^{\mathcal I}}(\partial_{\mathcal I}N_M)_{ij}
                  (\hbox{scaled crossed coordinates})\,\dd s.
\]
To justify invariance, a zero whole cut makes the initial matrix block diagonal; positive root and Cholesky preserve that contiguous decomposition at every step. Repeated one-variable integral division proves the displayed identity. Derivatives of $g$ through order two require at most $|\mathcal I|+2\le4$ derivatives of $N_M$, so Lemma~\ref{lem:jets} bounds them by $A_XQ_M^U$. The same bound holds for $f_{i,M}$ through order two: an internal multiplier is its first link, and a cut multiplier is the once-divided first link.

Write $Q=Q_M$ and set
\begin{equation}\label{eq:inverse-constants}
 \begin{split}
 H_{\rm inv}&=2U+3b_{\rm mult},\\
 A_{\rm inv}&=c_0^{-1}+2A_Xc_0^{-2}+2A_X^2c_0^{-3}.
 \end{split}
\end{equation}
The identities $D(1/f)=-Df/f^2$ and
$D^2(1/f)=2Df\otimes Df/f^3-D^2f/f^2$ show that $1/f$ and its first two derivatives are bounded by $A_{\rm inv}Q^{H_{\rm inv}}$. Exactly,
\begin{equation}\label{eq:finite-ratio}
 r_{ij,M}=Q^{-(j-i-1)/2}g_{ij,M}\prod_{i\le k<j}f_{k,M}^{-1}.
\end{equation}
There are at most $n$ factors, including $g$. A second product derivative contains at most $n^2$ single-second or ordered-first-derivative terms. Thus
\begin{equation}\label{eq:quotient-constants}
 \norm{D_\delta^2r_{ij,M}}\le C_rQ^{k_{\rm pref}},\quad
 k_{\rm pref}=U+(n-1)H_{\rm inv},\quad C_r=n^2A_XA_{\rm inv}^{n-1}.
\end{equation}

The parameter dependence of each calibration coordinate is $2\log f_{i,M}$ plus a parameter-independent constant: $\log|\delta_j|$ has canceled before differentiation. Its second derivative is at most
$C_{\log f}Q^{2U+2b_{\rm mult}}$, where
\[
 C_{\log f}=2(A_Xc_0^{-1}+A_X^2c_0^{-2}),\qquad
 C_{\rm cal}=n^2C_{\log f}.
\]
Since $\lambda_{\min}(K)\ge1/n^2$ and $n\ge3$, the vector second derivative in the $K^{-1}$ norm is bounded by $C_{\rm cal}Q^{k_{\rm pref}}$.

Conjugation by a diagonal sign matrix constant on each side of a cut reverses just that initial parameter. Positive root, positive-diagonal Cholesky and $\T$ intertwine this conjugation. The numerator and path product in a ratio have the same character. Each extended ratio and multiplier is therefore even in each cut parameter, so its gradient at zero vanishes, as does the calibration gradient. Apply Taylor's integral formula to these analytic components, then use $||u|-|v||\le|u-v|$ in the sum $S_M$. One may take
\begin{equation}\label{eq:Apar}
 A_{\rm par}=1+\frac{(n-1)(n-2)}2 B^{n-2}C_r+C_{\rm cal}.
\end{equation}
Taylor's factor $1/2$ has been absorbed with slack. No derivative of the nonsmooth absolute-value sum is used. For $q=1$ both cut directions and mixed fourth derivatives are retained. If all blocks are singleton, there are simply no internal calibration coordinates.
\end{proof}

%% file: sections/comparison.tex
\section{The reference and an all-time discrete comparison}\label{sec:comparison}

We now convert relative entry into a bound over the whole future. The first step is a discrete invariant tube. The second constructs the reference with effective entrance bounds. The last compares squared-link logarithms, whose nonexpansive metric avoids a waiting-time factor.

\subsection{A transverse tube with summable forcing}

Let $C_s$ bound the weighted remainder in~\eqref{eq:relative-map} on $|x_i|\le B$, $S\le1$. Choose an effective integer $Q_*$ large enough for that chart, nonnegative diagonals of $I+L_\ell/Q$, and
\begin{equation}\label{eq:tube-threshold}
 C_s/\sqrt Q\le s_*/16,\qquad s_*=(8B^2)^{-1},\qquad Q\ge Q_*.
\end{equation}

\begin{lemma}[Discrete transverse tube]\label{lem:tube}
If $Q_M\ge Q_*$ and $S_M\le s_*/2$, then $S_m\le s_*$ for all $m\ge M$. More precisely,
\begin{equation}\label{eq:tube-decay}
 S_m\le(Q_M/Q_m)^{1/4}A_M,\qquad
 A_M=S_M+8C_sQ_M^{-1/2}\le s_*.
\end{equation}
For the higher-diagonal part $H_m$ of $Z_m$ and $h_m=\log(Q_{m+1}/Q_m)$,
\begin{equation}\label{eq:forcing-sum}
 \norm{H_m}\le BS_m,\qquad
 \sum_{m\ge M}h_m\norm{H_m}^2\le3B^2A_M^2.
\end{equation}
\end{lemma}

\begin{proof}
Lemma~\ref{lem:ratios} and~\eqref{eq:nonlinear} give, while $S_m\le s_*$,
\begin{equation}\label{eq:tube-step}
 S_{m+1}\le(1-5/(16Q_m))S_m+C_sQ_m^{-3/2}.
\end{equation}
At $S=s_*$ its increasing scalar majorant is strictly below $s_*$ by~\eqref{eq:tube-threshold}; induction is a discrete first-exit proof. Weaken $5/16$ to $1/4$. Since
\[
 \prod_{j=k}^{m-1}(1-1/(4Q_j))\le(Q_k/Q_m)^{1/4},
\]
variation of constants proves~\eqref{eq:tube-decay}. For a source at $k$ the product starts at $k+1$; use $(1+1/Q_k)^{1/4}\le2^{1/4}$ and
$\sum_{q\ge Q}q^{-5/4}\le5Q^{-1/4}$, with $5\cdot2^{1/4}<8$.
Finally $|Z_{ij}|\le B|\sigma_{ij}|$, $h_m\le Q_m^{-1}$ and
$\sum_{q\ge Q}q^{-3/2}\le3Q^{-1/2}$ prove~\eqref{eq:forcing-sum}.
\end{proof}

\subsection{Effective entrance bounds for the reference}

For a positive bidiagonal solution let $v_i=x_i^2/4$. The equation is
\begin{equation}\label{eq:LV}
 v'=\diag(v)(\boldsymbol1-Kv).
\end{equation}
The box $0\le v_i\le i(n-i)$ is invariant: at its upper faces the outward derivative is nonpositive because $K(i(n-i))=\boldsymbol1$, and zero faces are invariant. Hence the reference norm is at most $\norm{W_n}\le B$, with
\begin{equation}\label{eq:reference-speed}
 \norm{Z'}\le V_B=(B+B^3)/2.
\end{equation}

\begin{lemma}[Reference construction and graded entrance]\label{lem:reference}
For all $A_1,A_2>0$ there is a unique entire positive bidiagonal solution satisfying~\eqref{eq:entrance}. There are effective constants $H_{\mathrm{e}},L_{\mathrm{e}},C_{\mathrm{e}},h_*>0$, depending only on the blocks, such that, with $h_j(\theta)=A_je^{\gamma_j\theta}$, whenever $\max h_j\le h_*$,
\begin{equation}\label{eq:graded}
 \zeta\le H_{\mathrm{e}}(h_1^2+h_2^2),\quad
 x_{c_j}\le L_{\mathrm{e}}h_j,\quad
 |x_{c_j}-h_j|\le C_{\mathrm{e}}h_j(h_1^2+h_2^2).
\end{equation}
Here $\zeta$ is the Euclidean displacement of the internal first links from $P$.
\end{lemma}

\begin{proof}
At the core, the internal first-link Jacobians are the negative symmetric blocks in~\eqref{eq:ground-state}; the two cut growth rates are $\gamma_j$. The latter follow from
$\GG_{c,c+1}/x_c=1/2+(x_{c-1}^2+x_{c+1}^2)/16$ at a zero cut, with missing neighbors zero.
On $\zeta+x_{c_1}+x_{c_2}\le1$, the polynomial remainder after this linearization obeys
\begin{equation}\label{eq:ref-remainders}
 \norm{R_D}\le C_{\rm ref0}(\zeta^2+x_{c_1}^2+x_{c_2}^2),\qquad
 |R_j|\le C_{\rm ref0}(\zeta+x_{c_1}^2+x_{c_2}^2)x_{c_j}.
\end{equation}
An integer $C_{\rm ref0}$ follows by expanding the finite cubic polynomial and summing absolute coefficients. Internal terms are even in each cut, and the $j$th cut term is odd in that cut and even in the other; these are the factors in~\eqref{eq:ref-remainders}.

Set $L_{\mathrm{e}}=2$, $H_{\mathrm{e}}=1+8C_{\rm ref0}L_{\mathrm{e}}^2$, $g=\min\gamma_j$ and
$C_{\mathrm{e}}=C_{\rm ref0}L_{\mathrm{e}}(H_{\mathrm{e}}+L_{\mathrm{e}}^2)/(2g)$.
Choose a positive dyadic $h_*\le1$ satisfying
\begin{align}\label{eq:eta-conditions}
 2H_{\mathrm{e}}h_*^2+2L_{\mathrm{e}}h_*&\le1/2,&
 4C_{\rm ref0}H_{\mathrm{e}}^2h_*^2&\le H_{\mathrm{e}}/4,\notag\\
 C_{\rm ref0}L_{\mathrm{e}}(H_{\mathrm{e}}+L_{\mathrm{e}}^2)h_*^2/g&\le1/2,&
 2C_{\mathrm{e}}h_*^2&\le1/4.
\end{align}
Start a cutoff solution at time $-T_0$ with internal links $P$ and cuts $h_j(-T_0)$. Under the provisional first two bounds in~\eqref{eq:graded}, stable internal convolution, weakened to $e^{-(\theta-s)/2}$, bounds the internal forcing by
$C_{\rm ref0}(2H_{\mathrm{e}}^2h_*^2+L_{\mathrm{e}}^2)(h_1^2+h_2^2)$ and its convolution by $H_{\mathrm{e}}(h_1^2+h_2^2)/2$.
The cut forcing is at most
$C_{\rm ref0}L_{\mathrm{e}}(H_{\mathrm{e}}+L_{\mathrm{e}}^2)h_j(h_1^2+h_2^2)$;
integration of each squared weight divides it by $2\gamma_k$. This gives the third bound and improves the second to $x_{c_j}\le3h_j/2$. The initial errors vanish, so strict improvement proves~\eqref{eq:graded} by first exit, uniformly in the cutoff time.

For all sufficiently early cutoff times the initial data lie in the invariant full box. Bounded polynomial derivatives and diagonal compactness on finite time intervals give an entire limit as $T_0\to\infty$. The graded estimates give the prescribed past behavior and positivity on an early interval; multiplicative evolution preserves positivity thereafter.

For uniqueness, compare two positive solutions $v,w$ with the same entrances and put $\xi=\log v-\log w$. Exactly,
\begin{equation}\label{eq:log-contract}
 \frac12(\xi^TK^{-1}\xi)'=-\sum_i(\log v_i-\log w_i)(v_i-w_i)\le0.
\end{equation}
Every log ratio tends to zero in the past, including the cuts by their equivalent entrances. Thus $\xi=0$ at every later time. This proves uniqueness under the stated limit-only conditions. Time translation multiplies entrances by $e^{\gamma_j t}$.
\end{proof}

Let $Z_\delta=Z_{C_1\delta_1,C_2\delta_2}$. At $\tau=\log Q_M$ put $h_j=C_j\delta_jQ_M^{\gamma_j}$. Let $e_M$ be the $K^{-1}$ distance of the logarithms of the actual and reference squared links at that time. Internal core links are at least two; cut relative errors are controlled by~\eqref{eq:graded}. The inequality $|\log(1+u)|\le2|u|$ for $|u|\le1/2$ and~\eqref{eq:eta-conditions} therefore give
\begin{equation}\label{eq:reference-log}
 \norm{\log(\hbox{reference squared links/asymptotic squared links})}_{K^{-1}}
                  \le C_{\mathrm{ref}}(h_1^2+h_2^2),
\end{equation}
where any rational upper bound for
$\sqrt{n-1}\max(2H_{\mathrm{e}},4C_{\mathrm{e}})/\sqrt\lambda$ works. Empty internal coordinates need no lower bound. Proposition~\ref{prop:entry} now yields
\begin{equation}\label{eq:full-entry}
 S_M+e_M\le AQ_M^{-\rho}+AQ_M^{k_{\rm pref}}(\delta_1^2+\delta_2^2)
        +C_{\mathrm{ref}}\sum_{j=1}^2 C_j^2\delta_j^2Q_M^{2\gamma_j},
\end{equation}
provided $M\ge N_{\rm z}$ and $\max h_j\le h_*$.

\subsection{Non-expansive comparison for the actual iteration}

\begin{proposition}[Direct all-time comparison]\label{prop:direct}
After increasing $Q_*$ effectively, if $Q_M\ge Q_*$ and $S_M\le s_*/2$, then for every integer $m_0\ge M\ge1$,
\begin{equation}\label{eq:direct}
 \sup_{m\ge m_0}\norm{\sqrt m\,N_m-Z_\delta(\log m)}
       \le C_D\bigl(e_M+S_M+Q_M^{-1/2}+1/m_0\bigr).
\end{equation}
The constant depends only on the dimension and the fixed normal-form bounds, not on either weak entry or the waiting duration.
\end{proposition}

\begin{proof}
For the full discrete matrix define $v_{m,i}=(Z_m)_{i,i+1}^2/4$, $u_m=\log v_m$, and
\[
 b_{m,i}=\sum_{k<i-1}(Z_m)_{k,i}^2-\sum_{k>i+1}(Z_m)_{i,k}^2,
 \qquad f_{m,i}=(b_{m,i}-b_{m,i+1})/8.
\]
The first-link cubic logarithmic equation is $\boldsymbol1-Kv_m+f_m$. Every higher-entry square contributes with opposite signs to two $b$ coordinates, so
\begin{equation}\label{eq:force-bound}
 \norm{f_m}_{K^{-1}}\le\norm{H_m}^2/(2\sqrt\lambda).
\end{equation}
Using~\eqref{eq:log-normal} with $h_m=\log(1+1/Q_m)$ gives
\begin{equation}\label{eq:log-discrete}
 u_{m+1}-u_m=h_m(\boldsymbol1-Kv_m+f_m)+O(Q_m^{-3/2}).
\end{equation}
This bound uses the exact positive multiplier and is uniform as any first link tends to zero.

Interpolate $u$ linearly between the knots $\tau_m=\log Q_m$. On each interval $e^{u_i}$ lies between its endpoint values, both at most $B^2/4$. Dividing~\eqref{eq:log-discrete} by $h_m$ gives a uniform bound on $u'$, hence $\norm{e^{u(\tau)}-v_m}\le C h_m$. Replacing $v_m$ by $e^{u(\tau)}$ yields, almost everywhere,
\begin{equation}\label{eq:interpolated}
 u'=\boldsymbol1-Ke^u+f_m+e(\tau),\qquad
 \norm{e(\tau)}_{K^{-1}}\le C_{\log}Q_m^{-1/2}.
\end{equation}
Here all constants follow from~\eqref{eq:log-normal}, the energy ball and $K$; no inverse small coordinate is introduced by interpolation.

Compare with the normalized squared links $w_i(\tau)=(Z_\delta(\tau))_{i,i+1}^2/4$, and put $\xi=u-\log w$. Since $(\log w)'=\boldsymbol1-Kw$, equation~\eqref{eq:interpolated} gives, almost everywhere,
\begin{align}\label{eq:forced-log-contract}
 \frac12\frac{\dd}{\dd\tau}(\xi^TK^{-1}\xi)
 &=-\sum_i(u_i-\log w_i)(e^{u_i}-w_i)
                  +\ip{\xi}{f+e}_{K^{-1}}\notag\\
 &\le\norm{\xi}_{K^{-1}}\norm{f+e}_{K^{-1}}.
\end{align}
Every summand in the negative term is nonnegative by monotonicity of the exponential. Applying this inequality to $(\norm{\xi}_{K^{-1}}^2+\sigma^2)^{1/2}$ and then letting $\sigma\downarrow0$ gives
\[
 \norm{u(\tau)-\log w(\tau)}_{K^{-1}}
 \le e_M+\int_{\log Q_M}^{\tau}\norm{f+e}_{K^{-1}}\,\dd s.
\]
By~\eqref{eq:forcing-sum},\eqref{eq:force-bound} and~\eqref{eq:interpolated}, this is at most
\begin{equation}\label{eq:log-error}
 e_M+\frac{3B^2A_M^2}{2\sqrt\lambda}+3C_{\log}Q_M^{-1/2}
\end{equation}
over the entire future. The derivative of a first link $2e^{u_i/2}$ with respect to $u_i$ is at most $B/2$ between the two compared values, and $\norm\xi_2\le\sqrt\Lambda\norm\xi_{K^{-1}}$. Thus at all knots
\begin{equation}\label{eq:matrix-error}
 \norm{Z_m-Z_\delta(\log Q_m)}\le
 BA_M+\frac{B\sqrt\Lambda}{2}
 \left(e_M+\frac{3B^2A_M^2}{2\sqrt\lambda}+3C_{\log}Q_M^{-1/2}\right).
\end{equation}
Finally, replacing $\sqrt{m+1}N_m$ by $\sqrt mN_m$ and $\log(m+1)$ by $\log m$ costs at most $(B+V_B)/m_0$, by~\eqref{eq:reference-speed}.

For an explicit assembly set $C_{\rm tube}=B+3B^3\sqrt\Lambda/(4\sqrt\lambda)$. Since $A_M\le s_*\le1$, replace $A_M^2$ by $A_M$ in~\eqref{eq:matrix-error}. Any rational upper bound
\begin{equation}\label{eq:CD}
 C_D\ge\max\left(C_{\rm tube},\frac{B\sqrt\Lambda}{2},
 8C_sC_{\rm tube}+\frac{3B\sqrt\Lambda C_{\log}}2,B+V_B,1\right)
\end{equation}
proves~\eqref{eq:direct}. This contains no long-time continuous-dependence constant.
\end{proof}

The proposition is a narrow direct comparison for this positive first-link family after relative entry. It does not assert a new verification of the broader historical matrix discrete/continuous transfer theorem. In particular, no monotonicity of the discrete self-commutator norm is assumed; the decreasing quantity used here is the exact energy of Lemma~\ref{lem:energy}.

%% file: sections/assembly.tex
\section{Proof of the power-law estimate}\label{sec:assembly}

For orientation, the previously defined growth degrees enter the final exponent through
\[
 D_{\rm jet}\longrightarrow U\longrightarrow H_{\rm inv}
 \longrightarrow k_{\rm pref}\longrightarrow J_{\rm pref}
 \longrightarrow\chi\longrightarrow\eta.
\]
The fixed dimension and multiplier degree also enter $H_{\rm inv}$ and $k_{\rm pref}$ as in Section~\ref{subsec:polynomial}. The rational lower bound $\beta_-$ enters through $\nu$, and $\rho$ through the final choice $\eta=\rho\chi$. This is a dependency guide to the existing definitions, not an additional estimate.

All constants are constructed before the growing prefix is chosen. The polynomial bound of Section~\ref{subsec:polynomial} permits $M$ to be a small power of $1/\varepsilon$; Proposition~\ref{prop:direct} then carries its entry error over the entire future.

Time translation in Lemma~\ref{lem:reference} gives the exact identity
\begin{equation}\label{eq:time-id}
 Z_\delta(\log m)=\Zref_{dL}(\log m-T)
\end{equation}
for $\delta_1=a\varepsilon^{\alpha_0+d}$ and $\delta_2=b\varepsilon^\beta$: multiplication of the entrance amplitudes by $e^{\gamma_jT}$ gives $aC_1e^{-dL}$ and $bC_2$, respectively.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Fix rational bounds $\overline A\ge\max(a,b,1)$ and $0<\beta_-\le\beta$. Set
\begin{equation}\label{eq:weak-exp}
 d_*=\frac{\beta_-\gamma_1}{4\gamma_2},\qquad
 \nu=\beta_-\min\left(1,\frac{3\gamma_1}{4\gamma_2}\right).
\end{equation}
For $|d|\le d_*$ we have $\alpha_0+d\ge\nu$ and $\beta\ge\nu$, so
$\delta_1^2+\delta_2^2\le2\overline A^2\varepsilon^{2\nu}$.
Construct $A,N_{\rm z},k_{\rm pref}$ in~\eqref{eq:full-entry} and the reference/comparison constants. Define
\begin{equation}\label{eq:power-exponent}
 J_{\rm pref}=\max\{k_{\rm pref},\lceil2\gamma_1\rceil,
                         \lceil2\gamma_2\rceil,1\},\qquad
 \chi=\frac{\nu}{J_{\rm pref}+1},\qquad \eta=\rho\chi.
\end{equation}
All are rational, except for the indicated integer; in particular $0<\eta<\nu$. The following rational bounds avoid nonrational constant powers of two:
\begin{equation}\label{eq:assembly-constants}
 \begin{split}
 H_{\rm p}&=2^{k_{\rm pref}+1}A\overline A^2,\\
 H_{\rm r}&=C_{\mathrm{ref}}\overline A^2
                 \sum_{j=1}^2 2^{\lceil2\gamma_j\rceil}C_j^2,\\
 H_{\rm h}&=\overline A\,2^{\lceil\max_j\gamma_j\rceil},\qquad
 H_{\rm tot}=A+H_{\rm p}+H_{\rm r}.
 \end{split}
\end{equation}
Here $C_j^2$ is rational and $C_j\le1$.

Let $N_{\rm ent}=\max(1,N_{\rm z},Q_*)$. Choose an integer $m_*$ such that
\begin{equation}\label{eq:time-threshold}
 m_*\ge N_{\rm ent},\qquad A(m_*+1)^{-\rho}\le s_*/8.
\end{equation}
Choose a positive rational $\varepsilon_*$ no larger than each of
\begin{equation}\label{eq:threshold-recipe}
 \frac12,\quad \overline A^{-1/\nu},\quad
 (N_{\rm ent}+1)^{-1/\chi},\quad
 (h_*/H_{\rm h})^{2/\nu},\quad
 [s_*/(8H_{\rm tot})]^{1/\eta}.
\end{equation}
These are terminating finite tests: a positive dyadic witness with slack is found by integer-power comparisons after clearing rational exponents. They depend on the previously constructed constants, whose general numerical evaluation is not claimed.

Only now, for $\varepsilon\le\varepsilon_*$ and $m_0\ge m_*$, choose
\begin{equation}\label{eq:burnin}
 M=\min\{m_0,\lfloor\varepsilon^{-\chi}\rfloor\},\qquad Q=M+1.
\end{equation}
The second bound in~\eqref{eq:threshold-recipe} puts the weak entries in the unit square. The third bound and~\eqref{eq:time-threshold} give $M\ge N_{\rm ent}$ and thus $Q\ge Q_*$. The elementary floor bounds are
\begin{equation}\label{eq:floor-bounds}
 \min\{m_0+1,\varepsilon^{-\chi}\}\le Q\le2\varepsilon^{-\chi},\qquad
 Q^{-\rho}\le(m_0+1)^{-\rho}+\varepsilon^\eta.
\end{equation}
They cover both possible orderings of $m_0$ and the power-scale prefix.

Since $k_{\rm pref},2\gamma_j\le J_{\rm pref}$, we have
$2\nu-\chi k_{\rm pref}\ge\nu$ and $2\nu-2\chi\gamma_j\ge\nu$. Consequently
\begin{align}\label{eq:small-terms}
 A Q^{k_{\rm pref}}(\delta_1^2+\delta_2^2)&\le H_{\rm p}\varepsilon^\nu,\notag\\
 C_{\mathrm{ref}}\sum_j C_j^2\delta_j^2Q^{2\gamma_j}
             &\le H_{\rm r}\varepsilon^\nu,\\
 \max_j C_j\delta_jQ^{\gamma_j}
             &\le H_{\rm h}\varepsilon^{\nu/2}\le h_*.\notag
\end{align}
Thus every entry hypothesis is satisfied. From~\eqref{eq:full-entry},~\eqref{eq:floor-bounds} and $\eta<\nu$,
\begin{equation}\label{eq:assembled-entry}
 S_M+e_M\le A(m_0+1)^{-\rho}+H_{\rm tot}\varepsilon^\eta\le s_*/4.
\end{equation}
The two terms are at most $s_*/8$ by the time threshold and the last small-parameter threshold. In particular $S_M\le s_*/2$, as required by Proposition~\ref{prop:direct}.

Apply that proposition and use $Q^{-1/2}\le Q^{-\rho}$ and $1/m_0\le2(m_0+1)^{-\rho}$. It gives
\begin{align}\label{eq:assembled}
 \text{error}\le C_D\bigl[(A+3)(m_0+1)^{-\rho}
                +(A+1+H_{\rm p}+H_{\rm r})\varepsilon^\eta\bigr].
\end{align}
Any rational
\begin{equation}\label{eq:final-C}
 C\ge C_D(A+3+H_{\rm p}+H_{\rm r})
\end{equation}
suffices for~\eqref{eq:main}. Every estimate holds for $|d|\le d_*$ and every integer $m\ge m_0$; the shrinking envelope simply selects a subset of those gaps. Identity~\eqref{eq:time-id} finishes the proof.
\end{proof}

\paragraph{A sufficient tolerance rule.}
Once the constants are constructed, an error tolerance $\tau_{\rm tol}>0$ is ensured by~\eqref{eq:conditions}, $\varepsilon\le\varepsilon_*$ and
\[
 m_0+1\ge(2C/\tau_{\rm tol})^{1/\rho},\qquad
 \varepsilon\le(\tau_{\rm tol}/(2C))^{1/\eta}.
\]
This is a mathematical prescription, not an evaluated numerical certificate. Neither the proof nor this prescription ties $\omega(\varepsilon)$ to $L$ or $m_0$.

%% file: sections/assurance.tex
\section{Scope, further extensions, and assurance}\label{sec:assurance}

\subsection{Scope and further directions}
The result keeps the real positive, fixed-data three-block scope of the transition paper. It strengthens the conclusion by a conservative power-law modulus, not by enlarging the family. The constants can be very large. A practical certified constant generator, an optimal power exponent and the endpoint rate are separate questions. The argument does not provide a complex-phase or generic-perturbation extension, or a further theorem with varying dimension or data. For the fixed data, the constant recipe uses the rational upper bound $\overline A$ and lower bound $\beta_-$ specified in Theorem~\ref{thm:main}. Earlier released editions are preserved.

\subsection{Research standard, status and verification}
The author's own published research and verification protocol is the \emph{AI Assisted Mathematical Research Public Release Standard (AIM-R)}, version 2.6 Accepted, adopted 22 October 2026~\cite{AIMR}. It is an author-adopted protocol, not external accreditation. Theorem~\ref{thm:main} and the new supporting results retain candidate status. Their support is the conventional argument in this paper and the finite algebraic diagnostics described below; no established-status verification route has been completed. The material trust base includes real-algebraic decision, analytic matrix functions, finite-dimensional ODE theory and compactness. There is no theorem-prover verification of the general result.

The exact claim-to-premise map and matching Research Assurance Record are in the Version 2 support. Claude's adversarial AI review examined the integrated power-law argument, including its constants and uniformity, and found no mathematical defect in the examined scope. ChatGPT subsequently read the full manuscript and reconstructed representative arguments from it, finding no essential exposition repair. The report records the actual reviewed editions, accepted premises and examination limits. The complete fresh-context review and saved checkpoints are retained. The governing readability assessment is accepted with a disclosed administrative exception: nonmathematical return instructions were opened early. No exception-free execution of that packet-opening sequence or human examination is claimed. The support records the acceptance rationale and the unchanged-scope carry to this edition.

\subsection{AI assistance and actual human assessment}
OpenAI Codex supplied substantive assistance with the derivation, proof development, code, literature assessment and exposition. Claude (Anthropic) provided adversarial AI review of the integrated power-law argument and a later specialist-readability reconstruction; ChatGPT (OpenAI) provided specialist-readability review of this power-law manuscript and of the preceding logarithmic edition. The report records the actual scopes and exposure limits. Robert Barritz selected the direction, fixed the scope and authorized the bounded phases. No human mathematical examination of this new argument is recorded. The participating writing and checking passes are not independent review or evidence of human understanding.

\subsection{Tools and computational resources}
The proof is analytical. Python standard-library rational arithmetic checks finite ground-state and cut-filtration examples, small formal root/Cholesky expansions, and conditional rational threshold and quotient calculations; these are diagnostics, not exhaustive coverage of the theorem. They include deliberate wrong-coefficient controls. The general effective constant construction is mathematical and has not been implemented as a certified numerical generator. The quick checks need no solver, accelerator, network or external AI service. The editable paper is typeset with pdf\LaTeX; precise versions and local execution details belong to the report.

\subsection{Reproducibility and supporting material}
The matching support file is \suppfile. Its entry point is \texttt{README.md}; the subordinate \nolinkurl{VERIFICATION_AND_REPRODUCIBILITY_REPORT.md} records the checked scope, trust dependencies and execution evidence. It includes the editable \LaTeX{} source, finite diagnostic code, claim/dependency map, Research Assurance Record and manifest. Run \texttt{python -B code/reproduce.py --out work/replay} for the small exact diagnostics, and use the build guide for the optional source-to-PDF route. The support includes the exact reading PDF. Manifest equality checks identity, not mathematics. This edition belongs to the quantitative paper's existing version family~\cite{QuantitativeV1}.

\subsection{Reuse and declarations}
The original article, code and supporting text are offered under \href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0 1.0}. Cited and carried third-party material retains its original rights; its inclusion in the support does not relicense it.

\subsection{Corrections}
Robert Barritz is responsible for receiving reports through the approved form,
\url{https://tally.so/r/XxVr7O}. Please identify Preprint Version 2 and the affected statement or passage. Released editions will be preserved and substantive corrections linked to the affected version. The response process in the cited protocol applies; the support records the current disposition. The version and its exact support identities distinguish corrections to this edition.

%% file: sections/effectivity.tex
\section{A terminating construction for the constants}\label{app:effectivity}

The proof uses local bounds for analytic functions on explicitly specified compact domains, and a finite entry search for the disconnected orbit. We describe a conservative procedure to make those constants effective. This is not an implementation or complexity claim.

\subsection{Matrix graphs and derivative bounds}
The map~\eqref{eq:map} is real analytic and semialgebraic. Its graph is specified by polynomial equations for the symmetric positive matrix $P_N$ with
$P_N^2=(I+N)^T(I+N)$, the positive-diagonal upper matrix $R$ with $R^TR=P_N$, and the output $Y$ with $YR=RN$. Positivity is expressible by principal minors and diagonal inequalities. Uniqueness selects the intended branches.

Differentiate these equations to any fixed finite order. For root derivatives the linear operator is $V\mapsto P_NV+VP_N$ on symmetric matrices; for Cholesky derivatives it is $V\mapsto R^TV+V^TR$ on upper triangular matrices. They are invertible on the displayed positive domains. Higher orders use the same operators with polynomial right sides formed from lower derivatives. Inverse and positive-quotient derivatives are rational expressions in these variables.

On a compact semialgebraic input domain, enumerate integers $D=1,2,\ldots$ and decide the real-algebraic sentence that every desired derivative component has absolute value at most $D$. Effective quantifier elimination over real closed fields decides each sentence~\cite[Section 2.1, Theorem 2.1 and Section 2.1.1]{Basu}. Continuity on the compact domain proves that the search terminates. If $s=n(n-1)/2$ and every coordinate partial of a $j$th matrix derivative is bounded by $M_j$, the multilinear norm is at most $s^{(j+1)/2}M_j$ by the coordinate $\ell^1/\ell^2$ inequality in each argument. The rational upper bound $s^{j+1}M_j$ suffices. A scalar second derivative needs at most $sM_2$. In Section~\ref{subsec:polynomial}, only matrix derivatives through order four and scalar second derivatives are required. Algebraic constants such as core links are represented by defining polynomials and isolating intervals. This uses only rational/algebraic formulas, not a decision procedure for the real exponential field.

For a removable quotient in Lemma~\ref{lem:ratios}, take the closure of its graph off the coordinate planes. This includes the remainders obtained by division by $t^3$ in~\eqref{eq:normalform} and~\eqref{eq:relative-map} at $t=0$; their analytic extensions may equivalently be bounded by the corresponding higher $t$-derivatives. Analytic division proves that this closure is the graph of one function. Derivatives on the planes can be specified by the ordinary epsilon--delta definition of the difference-quotient limit, a first-order real-algebraic formula over that graph, then eliminated. Repeating this for the finitely many derivative orders supplies an effective fallback at the removable points as well as away from them. Logarithm derivatives needed in the proof are rational expressions in positive multipliers and their derivatives; their values need not be included in a semialgebraic graph.

The domains have specified nonsingularity margins. On $\norm N\le B_0$, the inverse polynomial gives
$\norm{(I+N)^{-1}}\le\sum_{j=0}^{n-1}B_0^j$, so the smallest singular value is bounded below explicitly. In the local normal form, $|t|\norm Z\le1/16$ gives a fixed margin. In the relative box, $\norm Z\le nB^{n-1}$ and $|t|\le(16nB^{n-1})^{-1}$ do the same; first-link multipliers stay positive. For internal local coordinates choose a compact box with internal links at least one. Cross-coefficient extraction uses only zero and unit cross coordinates. Thus no effective constant is justified solely by an unknown positive compactness minimum.

\subsection{Entry and elementary threshold operations}
The background initial matrices and all their finite iterates are algebraic. The strict local test in Lemma~\ref{lem:background} is decidable in real algebraic numbers; convergence proves that enumerating the iterates eventually passes it. One may instead refine rigorous algebraic enclosures to certify a successful strict inequality. The initial cross jets at the resulting finite index are obtained by differentiating the same root/Cholesky equations through cut degrees $(0,0),(1,0),(0,1),(1,1)$. Their finite sizes can also be bounded by Lemma~\ref{lem:finite-prefix}. This is a terminating entry procedure, not an a priori efficiency bound.

All later operations are finite sums, products, rational powers, integer rounding and elementary upper enclosures. Use rational lower bounds for $\lambda$ and upper bounds for $\Lambda$, or isolate their algebraic values. Rational bounds $\overline A\ge\max(a,b,1)$ and $0<\beta_-\le\beta$ provide the displayed $\nu$ and all later data-dependent constants. The theorem keeps the data fixed; these bounds state exactly how those data enter the construction. The final thresholds~\eqref{eq:time-threshold} and~\eqref{eq:threshold-recipe} require only rational powers and integer rounding: a dyadic candidate can be checked by clearing rational exponents. The multiplier lower bound replaces $e^{-b_{\rm mult}}$ by the rational $2^{-2b_{\rm mult}}$. No transcendental quantifier-elimination theorem is used.

These procedures establish mathematical computability of the constants. They have not been assembled or run as a general certified constant generator, and may be far too costly or conservative for practical tolerances. That limitation is distinct from an unspecified constant in the stated proof.